\documentclass[11pt]{article}
\usepackage[a4paper,margin=2.5cm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage[colorlinks=true,linkcolor=black,citecolor=black,urlcolor=black]{hyperref}
\newtheorem{theorem}{Theorem}

\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\E}{\mathbb E}
\newcommand{\PP}{\mathbb P}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\T}{{}^{\top}}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\rmax}{\rho_{\max}}
\DeclareMathOperator{\Var}{Var}
\DeclareMathOperator{\Cov}{Cov}
\DeclareMathOperator{\tr}{tr}

\title{LeJEPA with More Output Dimensions\\than Latent Variables}
\author{Sebastian Senge, Independent Researcher}
\date{}

\begin{document}
\maketitle

\begin{abstract}
LeJEPA asks that the embeddings of two views agree and that the embedding is normally distributed. In a world with $N$ standard normal latent variables and views with correlation $\rho$, both goals together identify the latent variables up to a rotation if the output dimension $M$ equals $N$. The over-complete case $M>N$, which is used in practice, has been stated as open. We show that an exactly normal embedding is then expensive: every such encoder has an alignment loss of at least $M(1-\rho^2)^{N/M}$, compared with $2N(1-\rho)$ for $M=N$. The bound follows from information theory and has a version for every pair of views. If $M$ is a multiple of $N$ the order $(1-\rho)^{N/M}$ is the right one, by an explicit encoder made of space-filling curves. No locally Lipschitz encoder has an exactly normal embedding for $M>N$, and no exactly normal embedding allows an exact linear readout of the latent variables. A small readout error forces a large alignment loss. Under whitening alone the picture is different. We give the optimal encoders in worlds with nuisance coordinates, and the latent variables are linearly identifiable exactly if they are among the $M$ most persistent coordinates, provided a spectral gap holds. For a finite weight $\mu$ of the normality penalty the constant encoder is the only optimum for $\mu<2M(1-\rho)$, and for $\rho$ close to 1 no linear encoder is near optimal. Most of the results are proved in Lean 4.
\end{abstract}

\section{Introduction}

LeJEPA \cite{lejepa} trains an encoder such that the embeddings of two views of one scene are close, while a penalty, SIGReg, moves the law of the embedding towards the standard normal law. In \cite{world} this is studied in a world with latent variables $z\sim N(0,I_N)$ and a second view $z'=\rho z+\sqrt{1-\rho^2}\,\eta$. If the output dimension $M$ of the encoder is $N$, every encoder that has an exactly normal embedding and the smallest alignment loss is an orthogonal map of $z$. In practice $M$ is often much larger than the number of latent variables. Whether the normality of the embedding still gives a usable approximate identifiability for $M>N$ is stated as open in \cite{energy}, and which subspace is kept for $M<N$ is stated as open in \cite{world}.

\paragraph{Results.} Let $L(h)=\E|h(z')-h(z)|^2$ be the alignment loss.
\begin{itemize}
\item \emph{Exact normality is expensive} (Theorems \ref{thm:lower} and \ref{thm:upper}). If $h(z)\sim N(0,I_M)$, then $L(h)\ge M(1-\rho^2)^{N/M}$. For $M=kN$ with $k\ge2$ some encoder has $L(h)\le C(1-\rho)^{N/M}$. So for $M>N$ the loss is far above the value $2N(1-\rho)$ of the matched case as $\rho\to1$.
\item \emph{It needs rough encoders} (Proposition \ref{prop:lip}, Theorem \ref{thm:entropy}). For $M>N$ no locally Lipschitz encoder has an exactly normal embedding. If the law of an embedding has a density and $\E|h|^2=M$, its relative entropy to the normal law is bounded from below in terms of the loss.
\item \emph{It excludes an exact linear readout} (Theorem \ref{thm:readout}). If a linear map recovers $z$ up to the mean squared error $\delta$, then $L(h)\ge(M-N)\bigl(1+\frac{\rho^2\delta}{N(1-\rho^2)}\bigr)^{-N/(M-N)}$.
\item \emph{Whitening alone} (Theorem \ref{thm:white}, Corollary \ref{cor:surplus}). We determine the smallest loss of encoders with identity covariance in worlds with nuisance coordinates. If a gap condition holds, the optimal encoders are the orthogonal maps of the $M$ most persistent coordinates. Without nuisance and for equal correlations, the surplus coordinates are filled with quadratic features if $M$ is not too large, and $z$ can be read off exactly.
\item \emph{Finite weight of the penalty} (Theorems \ref{thm:collapse} and \ref{thm:osc}, Proposition \ref{prop:leave}). For a small weight the constant encoder is the only optimum. For $\rho$ close to 1 and a fixed weight, no linear encoder is near optimal, but encoders that keep $z$ linearly readable and fill the surplus coordinates with oscillating functions of $z$ do much better.
\end{itemize}

In experiments with $M>N$ in \cite[Appendix H.13]{world} the surplus dimensions are collapsed or filled with nonlinear functions of $z$. The results give a possible reason for both.

\paragraph{Previous work.} Encoders with a covariance constraint that minimize the alignment loss pick the slowest eigenfunctions of the transition operator. This is the principle of slow feature analysis \cite{sfa,sprekeler}, and for joint-embedding predictive architectures the preference for slow features is described in \cite{sobal}. Theorem \ref{thm:white} applies this principle. New is the explicit answer in worlds with nuisance coordinates, including the role of quadratic features.

\section{Setting}

In the \emph{normal world}, $z\sim N(0,I_N)$ and $z'=\rho z+\sqrt{1-\rho^2}\,\eta$ with $\eta\sim N(0,I_N)$ independent of $z$ and $0\le\rho<1$. More generally a \emph{pair of views} $(x,x')$ has equal marginal laws. An encoder is a measurable map $h$ into $\R^M$ that is applied to both views, and $L(h)=\E|h(x')-h(x)|^2$. We call the embedding \emph{exactly normal} if $h(x)\sim N(0,I_M)$. This is the case in which the SIGReg statistic over all directions is 0. We write $\gamma_M$ for the law $N(0,I_M)$, $I(\cdot;\cdot)$ for the mutual information and $H(\cdot)$ for the differential entropy, with natural logarithms.

\section{Exactly normal embeddings}

\begin{theorem}[Lower bound]\label{thm:lower}
If $h(x)\sim N(0,I_M)$ and $I=I(x;x')<\infty$, then $L(h)\ge Me^{-2I/M}$. In the normal world
\[
L(h)\ge\max\bigl\{M(1-\rho^2)^{N/M},\ 2M(1-\rho)\bigr\}.
\]
\end{theorem}
\begin{proof}
Let $X=h(x)$ and $Y=h(x')$. Both have the law $\gamma_M$. By the data processing inequality $I(X;Y)\le I$. By the rate distortion function of $\gamma_M$ for the squared error \cite[Theorem 10.3.3]{cover}, $I(X;Y)\ge\frac M2\log(M/L)$ if $\E|X-Y|^2=L\le M$. So $L\ge Me^{-2I/M}$, which is trivial for $L>M$. In the normal world $I=\frac N2\log\frac1{1-\rho^2}$.

For the second term expand a function $f$ of $z$ with mean 0 in Hermite polynomials, with the part $f_d$ of degree $d$. Then $\E[f(z)f(z')]=\sum_{d\ge1}\rho^d\|f_d\|^2\le\rho\Var f$. Each coordinate of $h$ has mean 0 and variance 1, so $L=2M-2\sum_i\E[h_i(z)h_i(z')]\ge2M(1-\rho)$.
\end{proof}

For $M=N$ the first term is $N(1-\rho^2)$, and its ratio to the optimum $2N(1-\rho)$ tends to 1 as $\rho\to1$. For $M>N$ the ratio of the smallest loss to the matched optimum is at least of order $(1-\rho)^{-(M-N)/M}$.

\begin{theorem}[The order is sharp]\label{thm:upper}
Let $M=kN$ with an integer $k\ge2$. There are a constant $C_k$ and an encoder $h$ that does not depend on $\rho$ such that $h(z)\sim N(0,I_M)$ and, for all $0\le\rho<1$,
\[
L(h)\le C_k\,N\,(1-\rho)^{N/M}.
\]
\end{theorem}
\begin{proof}
It is enough to treat $N=1$ and to apply the result to each coordinate of $z$. So let $N=1$ and $M=k\ge2$. In this proof $C$ denotes constants that depend on $k$ only and may change from line to line.

\emph{Construction.} For $\kappa\in\Z^k$ let $Q_\kappa=\kappa+[0,1]^k$. Order the points of $\Z^k$ as $\kappa_1,\kappa_2,\dots$ such that $n_j=|\kappa_j|$ does not decrease. Then $n_{j+1}\le n_j+1$, since a unit step outward in one coordinate leads from $\kappa_j$ to a point with a norm in $(n_j,n_j+1]$. We write $Q_j=Q_{\kappa_j}$ and $m_j=\gamma_k(Q_j)$. The variable $|z|$ has the density $2\phi$ on $[0,\infty)$, where $\phi$ is the standard normal density. Divide $[0,\infty)$ into consecutive intervals $J_j=[y_{j-1},y_j)$ of mass $m_j$, with $y_0=0$. Let $H:[0,1]\to[0,1]^k$ be a Hilbert curve. It maps the uniform law to the uniform law and satisfies $|H(s)-H(t)|\le C|s-t|^{1/k}$ \cite[Section 2]{grids}. Let $\Psi_j:[0,1]^k\to Q_j$ map the uniform law to the normalized restriction of $\gamma_k$ to $Q_j$, by the monotone map in each coordinate. For $y\in J_j$ let $u_j(y)\in[0,1)$ be the mass of $[y_{j-1},y)$ divided by $m_j$, and put
\[
g(y)=\Psi_j(H(u_j(y))),\qquad h(z)=g(|z|).
\]
Then $h(z)\sim N(0,I_k)$.

\emph{Estimates for one cube.} Write $n=n_j$. On $Q_j$ we have $n-\sqrt k\le|x|\le n+\sqrt k$, so $m_j\ge C^{-1}e^{-n^2/2-Cn}$. The mass of $[y_{j-1},\infty)$ is $\sum_{i\ge j}m_i$. All these cubes lie in $\{|x|\ge n-\sqrt k\}$, so this mass is at most $Ce^{-n^2/2+Cn}$. Since the tail of $|z|$ satisfies $\phi(y)\le C(1+y)\,\PP(|z|\ge y)$ and $\PP(|z|\ge y)\le e^{-y^2/2}$, we get
\begin{equation}\label{eq:cube}
y_{j-1}\le n+C,\qquad\sup_{J_j}2\phi\le Ce^{-n^2/2+Cn}\le Ce^{Cn}m_j .
\end{equation}
For the first inequality we used that the mass of $[y_{j-1},\infty)$ is at least $m_j$. As $n_{j+1}\le n_j+1$, also $y_j\le n+C$. By \eqref{eq:cube} the function $u_j$ has a Lipschitz constant of at most $Ce^{Cn}$ on $J_j$. The $i$-th coordinate of $\Psi_j$ has a slope of at most the ratio of the maximum to the minimum of $\phi$ on an interval of length 1 with the end point $\kappa_{j,i}$, and this is at most $e^{n+1/2}$. So
\begin{equation}\label{eq:holder}
|g(y)-g(y')|\le Ce^{Cn_j}|y-y'|^{1/k}\qquad\text{for }y,y'\in J_j .
\end{equation}

\emph{Both views in one interval.} We have $\bigl||z|-|z'|\bigr|\le|z-z'|$ and $z'-z=-(1-\rho)z+\sqrt{1-\rho^2}\,\eta$, so $\E[|z'-z|^2\mid z]\le(1-\rho)(z^2+2)$, and by Jensen's inequality, as $k\ge2$, $\E[|z'-z|^{2/k}\mid z]\le C(1+|z|)(1-\rho)^{1/k}$. By \eqref{eq:holder} the contribution to $L(h)$ is at most
\[
C(1-\rho)^{1/k}\sum_jm_je^{Cn_j}(1+y_j)\le C(1-\rho)^{1/k},
\]
since $\sum_jm_je^{Cn_j}(1+n_j)\le C\,\E\,e^{C|X|}$ for $X\sim\gamma_k$, up to the value of $C$.

\emph{Views in different intervals.} Here we use $|h(z)-h(z')|^2\le2|h(z)|^2+2|h(z')|^2$. By symmetry the contribution is at most $4\sum_j(n_j+\sqrt k)^2\,\PP(|z|\in J_j,\,|z'|\notin J_j)$. If $|z|=y\in J_j$ and $|z'|\notin J_j$, then $|z'-z|$ is at least the distance of $y$ to an end point of $J_j$. Since $|z'-z|\le D_j:=(1-\rho)y_j+\sqrt{1-\rho^2}\,|\eta|$, and $D_j$ is independent of $z$,
\[
\PP(|z|\in J_j,\,|z'|\notin J_j)\le\sup_{J_j}2\phi\cdot2\int_0^\infty\PP(D_j\ge s)\dd s=2\sup_{J_j}2\phi\cdot\E D_j\le Ce^{-n_j^2/2+Cn_j}\sqrt{1-\rho} .
\]
The number of $\kappa\in\Z^k$ with $n\le|\kappa|<n+1$ is at most $C(1+n)^k$. So the sum over $j$ converges, and the contribution is at most $C\sqrt{1-\rho}\le C(1-\rho)^{1/k}$, as $k\ge2$.
\end{proof}

So $h$ jumps between the cubes, and the jumps cost no more than the unavoidable order.

\begin{remark}
\emph{Other dimensions.} If $M>N$ is not a multiple of $N$, give each coordinate of $z$ its own block of $\lfloor M/N\rfloor$ or $\lceil M/N\rceil$ output coordinates, with the identity for blocks of size 1. This gives an exactly normal embedding with $L(h)\le C(1-\rho)^{1/\lceil M/N\rceil}$. The exponent is smaller than $N/M$, and we do not know the right order in this case.
\end{remark}

\begin{remark}\label{rem:const}
\emph{The constant.} For $N=1$ and $M=2$ we computed the loss of a similar encoder with cells that are adapted to polar coordinates. Its ratio to the bound $2\sqrt{1-\rho^2}$ of Theorem \ref{thm:lower} lies between $4.9$ and $5.1$ at six values of $1-\rho$ from $10^{-10}$ to $10^{-5}$.
\end{remark}

\begin{proposition}\label{prop:lip}
Let $M>N$ and let $h:\R^N\to\R^M$ be locally Lipschitz. Then the law of $h(z)$ is singular with respect to the Lebesgue measure. In particular it is not $N(0,I_M)$.
\end{proposition}
\begin{proof}
$\R^N$ is a countable union of compact sets on which $h$ is Lipschitz. The image of each has Hausdorff dimension at most $N$, hence volume 0 in $\R^M$. So $h(\R^N)$ has volume 0 and carries the law of $h(z)$.
\end{proof}

This covers every neural network with locally Lipschitz activation functions.

\begin{theorem}[Embeddings with a density]\label{thm:entropy}
Let the law of $X=h(x)$ have a density, let $\E|X|^2=M$, $I=I(x;x')<\infty$ and $L(h)>0$, and let $K$ be the relative entropy of this law with respect to $N(0,I_M)$. Then
\[
K\ge\frac M2\log\frac M{L(h)}-I .
\]
In the normal world an encoder with $L(h)\le cN(1-\rho)$ has $K\ge\frac{M-N}2\log\frac1{1-\rho}-C$ with a constant $C$ that depends on $M$, $N$ and $c$ only.
\end{theorem}
\begin{proof}
We may assume $K<\infty$. Then $H(X)=\frac M2\log(2\pi)+\frac12\E|X|^2-K=\frac M2\log(2\pi e)-K$. With $Y=h(x')$ we have $H(X\mid Y)\le H(X-Y)\le\frac M2\log(2\pi eL/M)$, since among the random vectors $W$ with $\E|W|^2\le L$ the entropy is largest for $N(0,\frac LMI_M)$. So $I\ge I(X;Y)=H(X)-H(X\mid Y)\ge\frac M2\log\frac ML-K$. In the normal world insert $L\le cN(1-\rho)$ and $I=\frac N2\log\frac1{1-\rho^2}\le\frac N2\log\frac1{1-\rho}$.
\end{proof}

\begin{theorem}[Linear readout]\label{thm:readout}
Let $M>N$ and $h(z)\sim N(0,I_M)$ in the normal world. No linear map $A$ has $Ah(z)=z$ almost surely. If $\E|Ah(z)-z|^2\le\delta$ for some $A$, then
\begin{equation}\label{eq:readout}
L(h)\ge(M-N)\Bigl(1+\frac{\rho^2\delta}{N(1-\rho^2)}\Bigr)^{-N/(M-N)} .
\end{equation}
\end{theorem}
\begin{proof}
Let $r\le N$ be the rank of $A$. Choose an orthonormal frame of $\R^M$ in which $h=(h_1,w)$ with $h_1$ in the row space of $A$ and $w\in\R^{M-r}$. Then $w\sim N(0,I_{M-r})$ is independent of $u=Ah(z)$, and $w$ is a function of $z$. If $u=z$ almost surely, $w$ is a function of $u$ and independent of it, hence constant, which contradicts its variance.

Let $w'$ be the value of $w$ at the second view. Since $w'$ is a function of $z'$, and $w$ is independent of $u$ and a function of $z$,
\[
I(w;w')\le I(w;(z',u))=I(w;z'\mid u)\le I(z;z'\mid u)=H(z'\mid u)-H(z'\mid z).
\]
Here $H(z'\mid z)=\frac N2\log(2\pi e(1-\rho^2))$. As $z'-\rho u=\rho(z-u)+\sqrt{1-\rho^2}\,\eta$ has a mean square of at most $\rho^2\delta+N(1-\rho^2)$, we have $H(z'\mid u)\le\frac N2\log\bigl(2\pi e(\rho^2\delta+N(1-\rho^2))/N\bigr)$. So $e^{2I(w;w')}\le a^N$ with $a=1+\rho^2\delta/(N(1-\rho^2))$. As in the proof of Theorem \ref{thm:lower}, for the pair $(w,w')$, this gives $L(h)\ge\E|w-w'|^2\ge(M-r)\,a^{-N/(M-r)}$. The right side increases with $M-r\ge M-N$.
\end{proof}

So an exactly normal embedding with a readout error that is small against $1-\rho^2$ has an alignment loss of order $M-N$, as if the surplus features of the two views were independent. To reach the order $(1-\rho)^{N/M}$ of Theorem \ref{thm:lower} the readout error must be at least of order $(1-\rho^2)^{N/M}$. Under exact normality linear identifiability for $M>N$ is therefore only approximate.

\section{Whitening alone}

Now let $x\sim N(0,I_d)$ and $x_i'=\rho_ix_i+\sqrt{1-\rho_i^2}\,\eta_i$ with independent standard normal $\eta_i$ and $0\le\rho_i<1$. The latent $z$ consists of $N$ of the coordinates, and the others are nuisance. For $d=N$ and equal $\rho_i$ this is the normal world. The operator $Tf(x)=\E[f(x')\mid x]$ is self-adjoint on $L^2(\gamma_d)$. Its eigenfunctions are the products of Hermite polynomials, with the eigenvalues $\rho^\alpha=\rho_1^{\alpha_1}\cdots\rho_d^{\alpha_d}$ for $\alpha\in\mathbb N_0^d$. Let $\lambda_1\ge\lambda_2\ge\cdots$ be these numbers for $\alpha\ne0$, with multiplicity.

\begin{theorem}[Whitened encoders]\label{thm:white}
Every encoder with $\E h=0$ and $\E hh\T=I_M$ satisfies
\[
L(h)\ge2\,(M-\lambda_1-\dots-\lambda_M),
\]
and the bound is attained. If $\lambda_M>\lambda_{M+1}$, equality holds exactly if the coordinates of $h$ span the sum of the eigenspaces for $\lambda_1,\dots,\lambda_M$.

Let $M\le d$ and let the $M$-th largest of the $\rho_i$ be larger than the next one (if $M<d$) and larger than $\max_i\rho_i^2$. Then the optimal encoders are $h=Q\,(x_i)_{i\in S}$ with an orthogonal $Q$ and the set $S$ of the $M$ most persistent coordinates. They are exactly normal, so they are also optimal among the exactly normal encoders. The latent $z$ is a linear function of $h(x)$ for an optimal $h$ if and only if all its coordinates belong to $S$.
\end{theorem}
\begin{proof}
We have $L(h)=2M-2\sum_i\langle h_i,Th_i\rangle$. The $h_i$ are orthonormal and orthogonal to the constants, so by the variational principle for the sum of the largest eigenvalues the sum is at most $\lambda_1+\dots+\lambda_M$, with the stated case of equality. The eigenvalues for $|\alpha|=1$ are the $\rho_i$, and the largest one for $|\alpha|\ge2$ is $\max_i\rho_i^2$. So under the two gaps $\lambda_1,\dots,\lambda_M$ are the $M$ largest $\rho_i$, with the eigenfunctions $x_i$, $i\in S$. A coordinate $x_j$ with $j\notin S$ is independent of $h(x)$.
\end{proof}

A nuisance coordinate with the correlation $\rho_1>\sqrt{\rho_z}$ contributes its quadratic feature with the eigenvalue $\rho_1^2>\rho_z$ before a latent coordinate with the correlation $\rho_z$ is used. So a very persistent nuisance can displace a latent variable twice.

\begin{corollary}[Surplus coordinates]\label{cor:surplus}
Let $d=N$, $\rho_i=\rho\in(0,1)$ and $N<M\le N+\frac{N(N+1)}2$. The smallest loss of whitened encoders is
\[
2N(1-\rho)+2(M-N)(1-\rho^2).
\]
The optimal encoders are, up to an orthogonal map, $z$ together with any $M-N$ orthonormal elements of the space spanned by the Hermite polynomials of degree 2. So $z$ is a linear function of $h(z)$ for each of them, and none of them is exactly normal.
\end{corollary}
\begin{proof}
The eigenvalue $\rho$ has the multiplicity $N$ and $\rho^2$ has $\frac{N(N+1)}2$. The smallest loss follows from Theorem \ref{thm:white}. If $\lambda_M=\lambda_{M+1}$, the variational principle has equality exactly if the span of the coordinates is the sum of the eigenspace for $\rho$ and an $(M-N)$-dimensional subspace of the one for $\rho^2$, and for $\lambda_M>\lambda_{M+1}$ this is the whole eigenspace. So a linear combination of its coordinates is a nonzero Hermite polynomial $q$ of degree 2. After a rotation $q=\sum_ia_i(z_i^2-1)$, whose fourth cumulant is $48\sum_ia_i^4>0$. So $q$ is not normal.
\end{proof}

So whitening alone keeps the loss at the order $1-\rho$ and $z$ exactly readable, while exact normality excludes both.

\section{A finite weight of the normality penalty}

LeJEPA adds the SIGReg statistic with a finite weight. For a direction $\theta$ and the weight function $e^{-t^2/2}$ the statistic is $\int_0^\infty|\varphi_\theta(t)-e^{-t^2/2}|^2e^{-t^2/2}\dd t$ with the characteristic function $\varphi_\theta$ of $\theta\cdot h(x)$. It equals $\frac{\sqrt{2\pi}}2$ times the squared maximum mean discrepancy between the law of $\theta\cdot h(x)$ and $N(0,1)$ for the kernel $e^{-(a-b)^2/2}$. Let $D(h)$ be the mean of this squared discrepancy over uniformly distributed unit vectors $\theta$, and
\[
J_\mu(h)=L(h)+\mu D(h),\qquad\mu>0 .
\]
The value for the zero embedding is $D(0)=1-\sqrt2+\frac1{\sqrt3}\approx0.1631$. For a linear encoder $h(z)=Az$ in the normal world
\begin{equation}\label{eq:g}
D(Az)=\E_\theta\,g(|A\T\theta|^2),\qquad g(v)=(1+2v)^{-1/2}-2(2+v)^{-1/2}+3^{-1/2}.
\end{equation}

\begin{theorem}[Total collapse]\label{thm:collapse}
Let $(x,x')$ be a pair of views with $\E[f(x)f(x')]\le\rmax\Var f(x)$ for all square-integrable $f$ with mean 0. For every encoder with finite second moments
\[
J_\mu(h)\ge J_\mu(0)+\Bigl(2(1-\rmax)-\frac\mu M\Bigr)\tr\Cov h(x).
\]
So for $\mu<2M(1-\rmax)$ the encoder $h=0$ is the only global minimizer among all encoders, up to null sets.
\end{theorem}
\begin{proof}
Let $X=h(x)$, $X'$ an independent copy and $Y\sim N(0,1)$. For a unit vector $\theta$ the squared discrepancy is
\[
\E\,e^{-(\theta\cdot(X-X'))^2/2}-2\,\E\,e^{-(\theta\cdot X-Y)^2/2}+\tfrac1{\sqrt3}.
\]
The first term is at least $1-\frac12\E(\theta\cdot(X-X'))^2=1-\Var(\theta\cdot X)$. The second one is $-\sqrt2\,\E\,e^{-(\theta\cdot X)^2/4}\ge-\sqrt2$. With $\E_\theta\theta\theta\T=I/M$ we get $D(h)\ge D(0)-\frac1M\tr\Cov X$. The assumption, applied to each centred coordinate, gives $L(h)\ge2(1-\rmax)\tr\Cov X$. If $\mu<2M(1-\rmax)$, equality with $J_\mu(0)$ needs $\Cov X=0$, so $X$ is a constant $b$, and $D(b)>D(0)$ for $b\ne0$.

It remains to exclude infinite second moments. Let $L(h)<\infty$ and let $f_n$ be a coordinate of $h$, cut off at $\pm n$. Cutting off does not increase differences, so $2(1-\rmax)\Var f_n\le\E|f_n(x)-f_n(x')|^2\le L(h)$. With an independent copy and Fatou's lemma the variance of the coordinate itself is finite.
\end{proof}

In the normal world $\rmax=\rho$, by the proof of Theorem \ref{thm:lower}.

\begin{proposition}[Leaving collapse]\label{prop:leave}
In the normal world with $M\ge N$ let $h=sUz$ with an isometry $U:\R^N\to\R^M$. Then
\[
J_\mu(h)=J_\mu(0)+\Bigl(2N(1-\rho)-\mu\,\frac NM\Bigl(1-\frac{\sqrt2}4\Bigr)\Bigr)s^2+O(s^4).
\]
So $h=0$ is not a local minimizer for $\mu>2M(1-\rho)/(1-\frac{\sqrt2}4)\approx3.09\,M(1-\rho)$.
\end{proposition}
\begin{proof}
$L(h)=2N(1-\rho)s^2$, and \eqref{eq:g} with $|A\T\theta|^2=s^2|U\T\theta|^2$, $g'(0)=-1+\frac{\sqrt2}4$ and $\E_\theta|U\T\theta|^2=\frac NM$.
\end{proof}

\begin{theorem}[Nonlinear surplus features]\label{thm:osc}
Let $M>N$ in the normal world.
\begin{enumerate}
\item[(a)] Every linear encoder has $J_\mu(Az)\ge\mu D^*$ with $D^*=\min_A\E_\theta\,g(|A\T\theta|^2)>0$.
\item[(b)] For every $\mu>0$ and $\varepsilon>0$ there is a Lipschitz encoder $h(z)=(z,s(z))$ with $J_\mu(h)\le\varepsilon$ for all $\rho$ sufficiently close to 1.
\end{enumerate}
So for $\rho$ close to 1 no linear encoder is near optimal, although $z$ can stay exactly linearly readable.
\end{theorem}
\begin{proof}
(a) $g(v)$ is the squared discrepancy between $N(0,v)$ and $N(0,1)$, so $g\ge0$ with equality only for $v=1$. For $M>N$ the continuous function $\theta\mapsto|A\T\theta|^2$ vanishes on the orthogonal complement of the range of $A$, so it is not 1 almost everywhere, and $D(Az)>0$. If $|A|\to\infty$ along a sequence, then along a subsequence $|A\T\theta|^2\to\infty$ for almost every $\theta$, and $D(Az)\to g(\infty)=3^{-1/2}>D(0)$. So the infimum is attained on a bounded set.

(b) Let $\Phi$ be the distribution function of $N(0,1)$, $\tau$ the triangle wave of period 1 with values in $[0,1]$, and $q_R$ the quantile function of $N(0,1)$ restricted to $[-R,R]$. For integers $K\ge1$ put
\[
s_i(z)=q_R\bigl(\tau(K^i\Phi(z_1))\bigr),\qquad i=1,\dots,M-N .
\]
These functions are Lipschitz. The variable $U=\Phi(z_1)$ is uniform. For integers $a_0,\dots,a_{M-N}$ that are not all 0 we have $\E\exp\bigl(2\pi\sqrt{-1}\,(a_0+a_1K+\dots+a_{M-N}K^{M-N})U\bigr)=0$ for all large $K$. So $(U,KU,\dots,K^{M-N}U)$ modulo 1 converges in law to the uniform law on the torus as $K\to\infty$, and $(z,s(z))$ converges in law to $z$ with $M-N$ independent coordinates with the restricted normal law. As $R\to\infty$ this tends to $N(0,I_M)$. $D$ is continuous for convergence in law, so $D(h)\le\varepsilon/(2\mu)$ for suitable $R$ and $K$. These are now fixed, and $L(h)\le C_{K,R}\,\E|z-z'|^2=2C_{K,R}N(1-\rho)$.
\end{proof}

\paragraph{Regimes for $M>N$.} The results fit to the following picture, of which the two outer parts are proved. For $\mu<2M(1-\rho)$ everything collapses. For $\rho$ close to 1 and a fixed $\mu$, encoders with nonlinear surplus features are better than all linear ones. In between, linear encoders with collapsed surplus coordinates are better than the nonlinear ones that we tested. For exact normality, $\mu=\infty$, an exact linear readout is impossible. For $N=1$ and $M=2$ we have $D^*=0.0393$. There we compared the best linear encoder numerically with the best one of the family in the proof of (b) with $R\ge1.5$. For $\mu=0.1$ the second one is better from some $1-\rho$ between $3\cdot10^{-4}$ and $10^{-3}$ on, and for $\mu=1$ from some $1-\rho$ between $3\cdot10^{-3}$ and $10^{-2}$ on. With smaller $R$ and a scaling of the encoder the change can come at a somewhat larger $1-\rho$.

\section{Formal proof}

The following is proved in Lean 4 \cite{lean} with Mathlib \cite{mathlib}: Theorem \ref{thm:lower} for every pair of views and the first term in the normal world, including the rate distortion bound; Proposition \ref{prop:lip}; the general bound of Theorem \ref{thm:entropy}; Theorem \ref{thm:readout}; Theorem \ref{thm:white}; in Corollary \ref{cor:surplus} the smallest loss and one optimal encoder that is not normal; and the inequality of Theorem \ref{thm:collapse} for finitely many directions $\theta_k$ with weights $w_k\ge0$, $\sum_kw_k=1$ and $\sum_kw_k\theta_k\theta_k\T=I/M$, with the correlation bound for each coordinate as a hypothesis. For each of these theorems there is a formal example that satisfies its assumptions.

For the second term of Theorem \ref{thm:lower} only the last step is formal: the bound follows from $L=2M-2\sum_ic_i$ and $c_i\le\rho$ for real numbers $c_i$. For the normal world in Theorem \ref{thm:entropy} the calculation is formal, with the data processing and the entropy inequality as hypotheses.

Not part of the formal proof are Theorem \ref{thm:upper}, the remarks, the form of all optimal encoders in Corollary \ref{cor:surplus}, the mean over the sphere and the uniqueness in Theorem \ref{thm:collapse}, Proposition \ref{prop:leave} and Theorem \ref{thm:osc}. The proofs use only the three standard axioms of Lean (propositional extensionality, choice and the soundness of quotients). They are in the repository \url{https://github.com/ssenge/LAIF}, folder \texttt{laif/lejepa-overcomplete-embedding}, together with the programs for the numerical values.

\section{Scope}

Except for the first parts of Theorems \ref{thm:lower}, \ref{thm:entropy} and \ref{thm:collapse}, the results concern worlds with normal latent variables. Exact normality means all directions. A statistic that vanishes for finitely many directions is a weaker condition and is not covered. The results concern the loss over all measurable encoders. They do not say what training finds, and no network was trained. Encoders with a predictor are not covered. For the finite weight, the boundary between linear and nonlinear surplus features is numerical, and the optimal encoders are not determined. The constant $C_k$ of Theorem \ref{thm:upper} is not explicit.

\section*{Use of AI}

The results, the proofs and the text of this paper are products of an autoresearch workflow (LAIF) in which AI models, mostly from Anthropic, searched for, derived, checked and wrote them. The author chose the problems and is responsible for the content.

\end{document}